\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,needspace}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{DOI: #1}}}
\allowdisplaybreaks[1]
\newcommand{\U}{\mathcal U}
\newcommand{\dist}{d_{\mathrm{pr}}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\un}{\mathrm U(n)}
\newcommand{\calN}{\mathcal N}
\hypersetup{pdftitle={Nonexistence of existential embeddings of free group factors into matrix ultraproducts},pdfauthor={Zhenyu Sun}}
\title{Nonexistence of existential embeddings of\\free group factors into matrix ultraproducts}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a negative answer to Problem~U.10 of Kunnawalkam Elayavalli. For every integer $s\ge2$ and for $s=\infty$, the free group factor $L(\mathbb F_s)$ admits no existential embedding into a tracial matrix ultraproduct. For each rank we obtain a single self-adjoint polynomial whose trace has a strictly larger supremum in matrices than in the factor, uniformly on a moment neighborhood of the free Haar law. This refutes Conjecture~1.2 of Hayes, Jekel and Kunnawalkam Elayavalli.

We construct a finite system of trace inequalities. Shared unitary variables randomize the singular vectors of prescribed matrix representatives and yield solutions in every matrix ultraproduct containing the factor. A solution in the factor would give chains of solutions with arbitrarily small steps along a rotation of the circular parameters. In a random matrix model, with probability tending to one, every such chain must make a jump of fixed size. Compression also gives a uniform gap above norm one for matching the quadratic coefficients of a single centered unitary.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Introduction}

A matrix model for a free Haar tuple reproduces its joint moments. Can one arrange that every finite system of moment conditions solvable over the model is approximately solvable inside the free group factor itself? Kunnawalkam Elayavalli asked this for the two-generator factor in Problem~U.10 on Peterson's list~\cite{Pet}.

Let $s\in\{2,3,\ldots\}\cup\{\infty\}$, let $M=L(\F_s)$ with canonical free Haar generators $u=(u_j)$, and write
\begin{equation*}
  \Q=\prod_\omega(M_{n_d}(\C),\tr_{n_d}),\qquad
  n_d\longrightarrow_\omega\infty ,
\end{equation*}
where $\omega$ is a free ultrafilter on $\N$. All traces are normalized, $\tr_n=\Tr/n$ and $\|x\|_2^2=\tau(x^*x)$. Embeddings are unital and trace preserving. We identify the domain with its image when the embedding is understood.

An embedding $M\subset\Q$ is \emph{existential} if the joint $*$-moments of any finite tuple in $\Q$ with parameters from $M$ can be approximated on each finite list of words by tuples in $M$ with the same operator norm bounds. This is equivalent to embedding every separable intermediate algebra into a tracial ultrapower of $M$ over its diagonal copy. Indeed, one can diagonalize on countable generating sets and extend the resulting moment-preserving map by the tracial GNS construction. Conversely, representatives in the ultrapower give the approximants. For unitary tuples we may require the approximants to be unitary. Include the squared $2$-norm defects of unitarity and use the polar decomposition, extending the polar part to a unitary in the finite factor. The estimate
\begin{equation}\label{polar}
     \inf_{v\in\U(M)}\|x-v\|_2
          \le\big\||x|-1\big\|_2\le\|x^*x-1\|_2
\end{equation}
also gives unitary representatives of ultraproduct unitaries.

\begin{theorem}\label{main}
For every $s\in\{2,3,\ldots\}\cup\{\infty\}$ there is no existential embedding of $L(\F_s)$ into $\Q$.
\end{theorem}

The case $s=2$ and $n_d=d$ answers Problem~U.10. Ordinary embeddings exist by asymptotic freeness~\cite[Theorem~2.1]{HP}. Hayes, Jekel and Kunnawalkam Elayavalli~\cite[Conjecture~1.2 and Theorem~1.3(2)]{HJK} ask whether independent Haar matrices yield existential embeddings almost surely. Their formulation compares two optimization problems. For a self-adjoint $*$-polynomial $P$ with scalar coefficients and a unitary parameter tuple $x$ in a tracial algebra $R$, put
\begin{equation*}
   \Lambda_R(P,x)=\sup_{v\in\U(R)^t}\tau_R(P(x,v)),
\end{equation*}
where $t$ is the number of auxiliary variables. In a matrix algebra write $\Lambda_n$. A moment neighborhood of $u$ imposes finitely many strict bounds $|\tr_n(w(x))-\tau(w(u))|<\delta$ on $*$-words $w$. Only finitely many generators are used even for $s=\infty$.

\begin{theorem}[A single polynomial]\label{poly}
For every such $s$ there exist $t$, a self-adjoint $*$-polynomial $P$, a constant $\varepsilon>0$, a moment neighborhood $\mathcal O$ of $u$ and an integer $n_0$ such that
\begin{equation}\label{uniform}
   \Lambda_n(P,x)\ge\Lambda_M(P,u)+\varepsilon
      \qquad(n\ge n_0,\ x\in\un^s\cap\mathcal O).
\end{equation}
One may take $P$ to be a negative sum of squares of self-adjoint polynomials.
\end{theorem}

For independent Haar unitaries $U^{(n)}$, the probability of $\mathcal O$ tends to one. Since a fixed polynomial is uniformly bounded on unitaries,~\eqref{uniform} implies
\begin{equation*}
 \liminf_{n\to\infty}\E\Lambda_n(P,U^{(n)})
       \ge\Lambda_M(P,u)+\varepsilon .
\end{equation*}
This contradicts the equality in~\cite[Conjecture~1.2]{HJK} for every finite rank $s\ge2$. The random Akemann--Ostrand conjecture~\cite[Conjecture~1.1]{HJK} concerns a weaker property of the same embeddings, namely weak coarseness. The companion paper~\cite[Theorem~1.1]{Sun} treats that norm problem. The proofs here are independent of its results.

\subsection{Why two scores are needed}

The proof uses the overlap gap method from random optimization~\cite{Gam}. Call the unitary over which we optimize a \emph{spin}. We give it two scores, each a real trace linear in Gaussian inputs. The correlation of a score at two spins is governed by a high power of their absolute trace overlap. Nearby spins can therefore have similar scores, but at a certain intermediate distance it is very unlikely that both score highly. As the Gaussian input rotates to an independent copy, a spin would have to cross this forbidden range to reach a high value at the other endpoint.

An arbitrary embedding gives us no control over the singular vectors of its matrix representatives. We introduce additional unitary variables, called \emph{masks}. Multiplying on both sides by independent Haar masks randomizes the singular vectors while preserving the singular values. Matching the latter to a Ginibre sample changes each score by an error tending to zero uniformly over the spin. The difficulty is that a solution in the factor could change the masks as the input rotates.

We therefore use $m$ spins and share all masks among them. Each mask from the first score occurs many times in the second, separated by fresh Haar parameters. Moving even one such mask far enough, modulo phase, makes the second scores nearly uncorrelated. As long as half of the spins are close to their initial positions, this prevents such a displacement. At the first $m/2$ exits, possibly at distinct times, the first scores can then be tested with just one common array of matrices and separate scalar phases. This is the step that keeps the number of matrix parameters to be discretized independent of $m$.

Section~\ref{sec:words} states the separation in large rank. Sections~\ref{sec:est} and~\ref{sec:lower} produce the matrix witnesses. Sections~\ref{sec:paths} and~\ref{sec:transfer} rule out witnesses in the factor and pass to all ranks. We convert the separating inequalities into one polynomial in Section~\ref{sec:single} and into quadratic tests on one unitary in Section~\ref{sec:norm}.

\section{Two trace inequalities per spin}\label{sec:words}

For each index $i$, the same spin $V_i$ will have to satisfy both inequalities. The first uses masks $A$ and the second uses $A$ together with fresh masks $B$. The words are chosen so that one can integrate their Haar parameters one at a time.

\subsection{The words and their parameters}

Take a large even integer $p$ and put
\begin{equation}\label{scales}
 L=\sqrt{(\log p)/2},\quad \eta=p^{-10},\quad
 \delta=p^{-.51},\quad a=p^{-.49},\quad D=p^{-.48}.
\end{equation}
All logarithms are natural unless a base is indicated. For unitaries define
\begin{equation*}
 q(V,W)=|\tau(V^*W)|,\qquad
 \dist(V,W)=\min_{|\lambda|=1}\|V-\lambda W\|_2
             =\sqrt{2-2q(V,W)} .
\end{equation*}
This is the metric on the quotient by scalar phases. For a list $C=(C_0,\ldots,C_p)$ write
\begin{equation*}
 P(C,V)=C_0\prod_{\ell=1}^p(V^{\sigma_\ell}C_\ell),
 \qquad \sigma_\ell=(-1)^{\ell+1},
\end{equation*}
where the exponent $-1$ denotes adjoint.

A scalar phase on $V$ cancels from $P(C,V)$ because $p$ is even. This explains our use of the projective metric $\dist$.

For $1\le i\le m$ use a unitary unknown $V_i$. The two arrays of unitary unknowns
\begin{equation*}
 A=(A_{jb})_{1\le j\le r,\ 0\le b\le p+2},\qquad
 B=(B_{jb})_{1\le j\le r',\ 0\le b\le p+2}
\end{equation*}
are common to all $i$. Write $h=r(p+3)$, $h'=r'(p+3)$. Choose a list $\nu(1),\ldots,\nu(hN)$ of indices of $A$ in which each occurs exactly $N$ times.

The parameters are standard circular elements $G_{ij},F_{ij}$ of $2$-norm one and Haar unitaries $U_{ij\ell},W_{ij\ell},U'_{ij\ell},W'_{ij\ell},J_{ijb}$. Take a freely independent family, with a distinct parameter for every symbol and index. The index $j$ ranges up to $r$ for the first score and $r'$ for the second. In both cases $0\le\ell\le p$, and $1\le b\le hN$ in the last family. A circular element is $(S_1+iS_2)/\sqrt2$ for two free standard semicirculars. Define
\begin{align*}
 C_{ij\ell}&=U_{ij\ell} A_{j,2+\ell}W_{ij\ell},\\
 C'_{ij\ell}&=U'_{ij\ell}B_{j,2+\ell}W'_{ij\ell}
                 \qquad (1\le\ell\le p),\\
 C'_{ij0}&=U'_{ij0} B_{j,2} W'_{ij0}
             \prod_{b=1}^{hN}(A_{\nu(b)}J_{ijb}).
\end{align*}
Write $C_{ij}$ and $C'_{ij}$ for the lists indexed by $\ell$. The scores are
\begin{align}
 H_i(V;A)&=r^{-1/2}\sum_{j=1}^r
       \re\tau(A_{j0}G_{ij} A_{j1}P(C_{ij},V)),\label{h}\\
 K_i(V;A,B)&=(r')^{-1/2}\sum_{j=1}^{r'}
       \re\tau(B_{j0}F_{ij} B_{j1}P(C'_{ij},V)).\label{k}
\end{align}
Each pair of scores is tested on the \emph{same} $V_i$. Cyclicity places the circular element first in each trace. The remaining word is an alternating product of unitary variables and distinct Haar parameters, starting and ending with variables. For instance, in the first score the remaining word starts with $A_{j1}$ and ends with $A_{j0}$. In the second score each occurrence of $A_{\nu(b)}$ has a different Haar separator $J_{ijb}$ on the right.

\subsection{Order of choices and the separation}

Choose $r$ sufficiently large for Lemma~\ref{cov} below with $2(p+1)$ Haar parameters per row. Next set
\begin{equation}\label{xi}
 0<\xi=\min\{1/10,\ .001L/(4\sqrt r(p+3))\},\qquad
 (1-\xi^2/8)^N\le\eta
\end{equation}
by taking $N$ sufficiently large. Choose $r'$ for the same lemma with $2(p+1)+hN$ Haar parameters per row. After fixing a rounding mesh $\lambda$ for both scores, choose $m$ even and sufficiently large as specified in Section~\ref{sec:paths}. In particular $h,h'$ do not depend on $m$.

\begin{proposition}\label{sep}
Put
\begin{equation}\label{rank}
   s_0=m\big[r(2p+4)+r'(2p+4+hN)\big].
\end{equation}
In $M=L(\F_s)$ with $s\ge s_0$, take distinct canonical generators for the Haar parameters and two more for each circular element, as specified in Section~\ref{sec:transfer}. With the preceding choices the following hold for sufficiently large $p$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item In every $\Q$ containing $M$ there are unitaries $A,B,V_i$ such that simultaneously for all $i$
\begin{equation*}
             H_i(V_i;A)\ge .815L,\qquad K_i(V_i;A,B)\ge .535L .
\end{equation*}
\item There are no such unitaries in $M$ even with the thresholds replaced by $.812L$ and $.532L$.
\end{enumerate}
\end{proposition}

In particular the single quantity
\begin{equation*}
 \Phi=\sup_{A,B,V_1,\ldots,V_m}\ \min_{1\le i\le m}
      \min\{H_i(V_i;A)/L-.812,\ K_i(V_i;A,B)/L-.532\}
\end{equation*}
over unitaries satisfies $\Phi^M\le0$ and $\Phi^\Q\ge.003$ with the same parameters. This form uses only a finite list of trace tests. No path or probability quantifier occurs in $\Phi$.

\subsection{Choice of scales}

At distance $u$ the correlation governing the scores will be approximately $(1-u^2/2)^p$. Its transition occurs at order $p^{-1/2}$. We use $\delta$ below this scale to approximate individual scores, and $a,D$ above it to make correlations small. The decay rate of the Haar volume at scale $a$ must beat the cost of one simultaneous exceedance. In the opposite direction, the number of close pairs at resolution $\delta$ must be smaller than the reciprocal probability of the joint tests imposed on them.

The table gives the leading coefficients in the bounds below, in units of $n^2\log p$. For each $p$ we take $n$ large first. The rates of decay in the probability bounds are recorded as positive numbers.
\begin{center}
\begin{tabular}{@{}llr@{}}
\hline
Quantity & Calculation & Rate\\
\hline
One spin meeting both targets & $(.82^2+.54^2)/2$ & $.482$\\
Haar ball of radius $a$ & $-\log a/\log p$ & $.490$\\
Close pairs in the spin net & $.51+(.51-.48)$ & $.540$\\
Displaced mask, three tests & $(.79^2+2\cdot .51^2)/2$ & $.57215$\\
Exit or independent endpoints & $.79^2$ & $.6241$\\
\hline
\end{tabular}
\end{center}
The strict inequalities $.482<.490$ and $.540<\min\{.57215,.6241\}$ leave room for the estimates below. All the requirements on $p$ are independent of the subsequent choices of $r,N,r',\lambda$ and $m$. These numbers, and hence the number of generators in~\eqref{rank}, are fixed before the matrix dimension tends to infinity.

\section{Geometry and conditional Gaussian estimates}\label{sec:est}

In this section $\tau=\tr_n=\Tr/n$ and $\|\cdot\|_2$ is normalized Hilbert--Schmidt norm. Constants denoted by $C,c$ are absolute unless otherwise indicated and may change at each occurrence.

\begin{lemma}\label{geometry}
For $0<u<1$, a maximal $u$-separated set $\calN_u$ for ordinary $2$-norm on $\un$ is a net with
\begin{equation*}
 |\calN_u|\le(C/u)^{n^2}.
\end{equation*}
For $u\le v<1$ the number of its points within projective distance $v$ of a given point is at most $(C/u)(Cv/u)^{n^2}$. For Haar measure $\mu$ and $0<v<1$,
\begin{equation*}
 \mu\{W:\dist(V,W)\le v\}\le(C/v)(Cv)^{n(n-1)} \quad(n\ge2).
\end{equation*}
\end{lemma}
\begin{proof}
The map $X\mapsto e^{iX}$ on Hermitian matrices is $1$-Lipschitz in $2$-norm by the integral formula for the difference. Principal angle logarithms have $2$-norm at most $\pi$, and at most $(\pi/2)\|U-1\|_2$ for a unitary $U$. Lift a separated set by these logarithms and pack Euclidean balls in real dimension $n^2$. For the local estimate, cover the phase circle by a $u$-net, translate each resulting ordinary ball of radius $v+u$ to the identity, and apply the same argument.

For the measure bound use a $v$-net of phases. In the ordinary $2v$-ball of the identity the eigenvalues $z_i$ satisfy $\sum_i|z_i-1|^2\le4nv^2$. Hence $\sum_{i<j}|z_i-z_j|^2\le4n^2v^2$. By arithmetic--geometric means, the squared Vandermonde is bounded by $(Cv)^{n(n-1)}$ there. The Weyl integration formula with normalized circle measure and factor $1/n!$~\cite[Theorem~3.1]{Meckes} proves the claim.
\end{proof}

\subsection{Conditional covariance}

A complex Ginibre matrix $G$ has independent entries $(X+iY)/\sqrt{2n}$, with $X,Y$ independent standard real Gaussians. For unitary $T,\widetilde T$,
\begin{equation}\label{gin}
 \E[\re\tr_n(GT)\re\tr_n(G\widetilde T)]
        =(2n^2)^{-1}\re\tr_n(T\widetilde T^*).
\end{equation}
In the random matrix version of~\eqref{h}--\eqref{k} all Haar parameters and all Ginibre matrices are independent. In a \emph{bare} score of $b$ rows we use the simpler expression
\begin{equation}\label{bare}
 X(V)=b^{-1/2}\sum_{j=1}^b\re\tr_n(G_jP(C_j,V)),
\end{equation}
where all $C_{j\ell}$ are independent Haar matrices independent of the $G_j$. Each of these three types of scores has conditional variance $1/(2n^2)$ at a fixed spin, given all Haar parameters and with deterministic masks.

For either masked score at two deterministic mask configurations, or for a bare score, let $T_j(V),\widetilde T_j(W)$ denote the unitary words after putting the Ginibre matrix first. Put
\begin{equation*}
 R(V,W)= b^{-1}\sum_{j=1}^b\re\tr_n(T_j(V)\widetilde T_j(W)^*).
\end{equation*}
This is the conditional correlation for common Gaussian input. If the second input is $\cos t\,G_j+\sin t\,\widehat G_j$ with independent copies $\widehat G_j$, the correlation is $\cos t\,R(V,W)$.

\begin{lemma}\label{cov}
Consider one of the scores above with $d$ independent Haar parameters per row, each used once and with disjoint parameters across rows. For each fixed pair of deterministic mask configurations, if $p$ is sufficiently large and $b\ge 2^{16}d\eta^{-2}\log p$, then
\begin{equation}\label{good}
 \Prob\left\{\sup_{V,W\in\un}|R(V,W)-\E R(V,W)|>\eta\right\}
                  \le e^{-20n^2\log p}.
\end{equation}
With identical masks, or in the bare case, $\E R=q(V,W)^p$. In general $|\E R|\le q(V,W)^p$. For the second score, if any one $A$-slot has projective distance at least $\xi/2$ between the two configurations then $|\E R|\le\eta$.
\end{lemma}
\begin{proof}
Write a row $T=D_0U_1D_1\cdots U_dD_d$ where the $U$'s are independent Haar and the $D$'s are deterministic letters, allowing identity letters at the ends. Integrating successively from the last Haar factor using $\E(UXU^*)=\tr_n(X)1$ gives
\begin{equation*}
 \E\tr_n(T\widetilde T^*)=\prod_{\ell=0}^d
                       \tr_n(D_\ell\widetilde D_\ell^*).
\end{equation*}
The $p$ spin letters contribute $q^p$ by alternation. Each other factor has modulus at most one. In~\eqref{k} the indicated $A$-slot contributes a factor of modulus at most $(1-\xi^2/8)^N$ in each row. This proves the mean assertions.

For fixed spins, telescoping both words in a row and using Cauchy--Schwarz over all slots gives Lipschitz constant $2\sqrt{d/b}$ for $R$ in the product $\ell^2$ metric built from normalized $2$-norms. In unnormalized Hilbert--Schmidt distance this constant is $2\sqrt{d/(nb)}$. Applying product Haar concentration~\cite[Corollary~17 in the arXiv version]{MM} to $R$ and $-R$ gives
\begin{equation*}
   \Prob\{|R-\E R|>\eta/2\}
     \le 2\exp\big(-n^2 b\eta^2/(192d)\big).
\end{equation*}
The absence of a further factor counting the Haar variables is important here. Both $R$ and $\E R$ are $p$-Lipschitz in each spin. A union bound on a pair of $\eta/(16p)$-nets from Lemma~\ref{geometry} costs at most $(16Cp/\eta)^{2n^2}$. Extending from this net loses at most $\eta/4$. Since $\eta=p^{-10}$ and $2^{16}/192>300$, this proves~\eqref{good}.
\end{proof}

\subsection{Discretizing the spins}

Call a comparison \emph{good} if the deviation in~\eqref{good} is at most $\eta$. A self-comparison uses the same masks in both words, and hence has mean correlation $q^p$. Only the dependence on the spin needs to be controlled in the next lemma.

\begin{lemma}\label{chain}
Fix a score $X$ of any of the three types and deterministic masks. Condition on Haar parameters with a good self-comparison. At any fixed time, with conditional probability at least $1-e^{-10n^2\log p}$,
\begin{equation*}
 \sup_{V\in\un}|X(V)-X(\pi_0 V)|\le .002L ,
\end{equation*}
where $\pi_0$ selects a nearest point of $\calN_\delta$. The estimate holds for all sufficiently large $p$ independently of the lengths of the portions of the words without spins.
\end{lemma}
\begin{proof}
Put $u_j=2^{-j}\delta$ and take nearest points $\pi_j V$ in $\calN_{u_j}$. For $\|V-W\|_2\le 2u_j$, the conditional variance of the increment is
\begin{equation*}
 \frac{1-R(V,W)}{n^2}
    \le\frac1{n^2}\min\{2p^2u_j^2,\ 2p u_j^2+\eta\}.
\end{equation*}
For the first bound write $1-R$ as half the average of $\|T_\ell(V)-T_\ell(W)\|_2^2$ over rows $\ell$ and telescope the $p$ spin letters. The second uses the good self-comparison and $1-q^p\le p(1-q)\le p\|V-W\|_2^2/2$. By the Gaussian tail bound, except with probability at most $e^{-10n^2\log p}$, all increments between points in consecutive nets at distance at most $2u_j$, for every $j\ge0$, are bounded by
\begin{equation*}
 16\min\{pu_j,\sqrt p\,u_j+\sqrt\eta\}
                         \sqrt{\log(C/u_j)} .
\end{equation*}
Indeed, the number of pairs at level $j$ is at most $(2C/u_j)^{2n^2}$, and the factor $16$ leaves the summable bound $\sum_{j\ge0}(u_j/C)^{30n^2}$. Through level $J=\lceil 5\log_2 p\rceil$ the displayed bounds sum to at most $C_1(\sqrt p\,\delta\sqrt{\log p} +\sqrt\eta(\log p)^{3/2})$. The remaining sum is at most $C_1p\delta 2^{-J}\sqrt{\log p}$. Together they are $o(L)$ as $p\to\infty$. Now telescope and use continuity of the sample functions.
\end{proof}

\Needspace{8\baselineskip}
\section{Existence of matrix witnesses}\label{sec:lower}

We first work with two independent fields. We then recover their joint law, up to a uniformly small error, by randomizing the masks in a fixed matrix model. Only this second step uses the prescribed embedding.

\subsection{Simultaneous high values}

\begin{lemma}\label{barelower}
Let $X,Y$ be independent bare scores with $r,r'$ rows. With probability tending to one as $n\to\infty$, some $V\in\un$ satisfies $X(V)\ge .817L$ and $Y(V)\ge .537L$.
\end{lemma}
\begin{proof}
Condition on Haar parameters with good self-comparisons for both fields, an event of probability tending to one by Lemma~\ref{cov}. All estimates in this proof are uniform over those parameters. Let $Z$ be the normalized Haar volume of spins for which $X(V)\ge .82L$ and $Y(V)\ge .54L$. Write $\alpha=.82^2+.54^2=.964$. By~\eqref{gin} and the one-dimensional Gaussian tail asymptotic, for fixed $p$,
\begin{equation*}
 \E Z=\exp\{-\alpha L^2 n^2+o(n^2)\}.
\end{equation*}
For $\dist(V,W)\ge a$, both correlations are bounded above by $\kappa=\exp(-p^{.02}/2)+\eta$ since $q^p\le e^{-pa^2/2}$. For each field, two exceedances imply an exceedance of the sum, whose variance is at most $(1+\kappa)/n^2$. Independence between fields therefore gives
\begin{equation*}
 \E Z^2\le
 (C/a)(Ca)^{n(n-1)}\E Z+
 \exp\{-2\alpha L^2 n^2/(1+\kappa)\}.
\end{equation*}
Here we used Lemma~\ref{geometry} and the one-point probability for the close pairs. After division by $(\E Z)^2$, the logarithm of the first term divided by $n^2$ is at most
\begin{equation*}
  \log C-(.49-\alpha/2)\log p+o_n(1)
       =\log C-.008\log p+o_n(1).
\end{equation*}
This is negative for large fixed $p$ and then all sufficiently large $n$. The corresponding bound for the second term is $2\alpha\kappa L^2/(1+\kappa)+o_n(1)$. Thus Cauchy--Schwarz gives
\begin{equation}\label{nonzero}
 \Prob\{Z>0\}\ge
       \exp\{-2\alpha\kappa L^2 n^2-o(n^2)\}.
\end{equation}

To pass from this exponentially small bound to high probability set
\begin{equation*}
 S=\max_{V\in\un}\min\{X(V)-.82L,Y(V)-.54L\}.
\end{equation*}
As a function of all standard real Gaussian coordinates $S$ is $1/(\sqrt2\,n)$-Lipschitz by~\eqref{gin}, since maxima and minima preserve a common Lipschitz bound. Gaussian concentration bounds each one-sided deviation of size $t$ from its conditional mean by $e^{-n^2t^2}$. Choose $p$ so that $2\alpha\kappa<10^{-6}$. If $\E S<-.001L$, the upper tail at zero contradicts~\eqref{nonzero} for large $n$. Thus $\E S\ge-.001L$, and the lower tail gives
\begin{equation*}
 \Prob\{S<-.003L\}\le\exp(-4\cdot10^{-6}L^2 n^2).
\end{equation*}
Removing the conditioning proves the lemma.
\end{proof}

\subsection{Fixed matrix representatives}

We use the following consequence of asymptotic freeness twice. Any finite independent family of Haar and Ginibre matrices converges jointly in $*$-moments almost surely to free Haar unitaries and circular elements. Indeed, first apply~\cite[Theorem~2.1]{HP} to the Haar matrices. Fix a realization with joint moment convergence. The resulting deterministic matrices are uniformly bounded, so~\cite[Corollary~3.4]{HP} applies to the Ginibre family with these auxiliary matrices. Fubini's theorem gives the assertion.

\begin{proof}[Proof of Proposition~\ref{sep}(1)]
Represent the fixed unitary parameters by unitaries in the matrices, using polar decomposition. Represent each circular parameter by a bounded sequence of matrices. We only use that the singular value distribution of each such sequence converges along $\omega$ to the law of the absolute value of the corresponding circular element. This follows from convergence of moments of $G^*G$ for a circular element $G$. There is no independence assumption on these representatives.

In each matrix algebra sample all entries of $A,B$ as independent Haar unitaries, shared over $i$. For a fixed $i$ the matrices $A_{j0}G_{ij}A_{j1}$ have independent bi-unitarily invariant laws with prescribed singular values. The $C_{ij\ell}$ are independent Haar, independent of these matrices. Conditional on all of $A$, the variables $B_{j0}F_{ij}B_{j1}$ have the corresponding laws for the second score. The $C'_{ij\ell}$ are again independent Haar and independent of those masked coefficients. In particular the entire extra product in $C'_{ij0}$ is then fixed and the fresh $B_{j,2}$ supplies Haar measure. The conditional joint law for the second score is constant as a function of $A$. Thus for this $i$ the two fields are independent.

For clarity, a matrix $T$ with prescribed singular values masked on both sides has the law $U\operatorname{diag}(s_k(T))W$ for independent Haar $U,W$ and ordered singular values $s_k$. Conditional on its singular values, a Ginibre matrix has the invariant probability law on the corresponding two-sided unitary orbit, by bi-unitary invariance and uniqueness of invariant measure. We can therefore couple the masked matrix to a Ginibre matrix by replacing the singular values by the ordered singular values of an independent Ginibre sample and keeping $U,W$. Its squared $2$-norm change is $n^{-1}\sum_k|s_k(T)-s_k(G^{\rm gin})|^2$. This tends to zero in probability along $\omega$ by the Ginibre singular value law and boundedness with high probability. Here are the details. Both empirical measures converge to the same law by convergence of the moments of the squared singular values. Their supports lie in a common fixed compact interval with probability tending to one. For the Ginibre bound, take $1/4$-nets of two complex Euclidean unit spheres, each of size at most $9^{2n}$. For fixed unit vectors $x,y$ the probability that $|x^*G^{\rm gin}y|>5$ is $e^{-25n}$, so $\|G^{\rm gin}\|\le10$ with probability tending to one.

Partition this interval into finitely many subintervals of length at most $\varepsilon$, with internal endpoints of zero limiting mass. Matching within each subinterval leaves a proportion tending to zero in probability along $\omega$. The remaining pairs have bounded cost, and ordering both lists minimizes the squared cost by the rearrangement inequality. Letting $\varepsilon$ decrease proves the asserted convergence. Use independent samples for the finitely many rows within this fixed system.

Cauchy--Schwarz in each trace bounds the resulting uniform change of a field by the sum of these $2$-norm changes divided by the square root of the row count. It is $o(1)$ in probability along $\omega$. Lemma~\ref{barelower} gives the required thresholds $.815L,.535L$ with probability tending to one along $\omega$ for each $i$. A union bound over the fixed $m$ systems gives simultaneous success for one common choice of $A,B$. Indeed, each failure probability is computed on the same space of masks, even though the couplings used to bound it may differ with $i$. The events for distinct $i$ need not be independent. Choose those masks and the resulting spins on an $\omega$-large set of indices and take their classes in the ultraproduct.
\end{proof}

\Needspace{8\baselineskip}
\section{An obstruction along a Gaussian rotation}\label{sec:paths}

Now use independent Haar and Ginibre parameters in~\eqref{h}--\eqref{k}. For $0\le t\le T=\pi/2$ rotate every Ginibre matrix, in both scores, according to
\begin{equation*}
 G_{ij}(t)=\cos t\,G_{ij}+\sin t\,\widehat G_{ij},
 \qquad F_{ij}(t)=\cos t\,F_{ij}+\sin t\,\widehat F_{ij}
\end{equation*}
with independent copies, leaving all Haar parameters fixed. Denote the resulting scores by $H_{i,t},K_{i,t}$. Say a configuration $(V,A,B)$ is high for system $i$ at time $t$ if
\begin{equation}\label{high}
 H_{i,t}(V;A)\ge .810L,\qquad K_{i,t}(V;A,B)\ge .530L.
\end{equation}

\subsection{Three estimates for a pair of spins}

The three events below correspond to a mask displacement, a spin leaving its initial neighborhood, and a spin that ends close to where it started. Each estimate is for a fixed choice of the masks. The spins themselves may depend arbitrarily on the random input.

\begin{lemma}\label{pairs}
Fix $i$, two times $0,t$ and deterministic masks $A^0,B^0,A^1,B^1$. Search over pairs $(V,W)$ with $\dist(V,W)\le 2D$. Use the masks with superscript $0$ at $V$ and time $0$, and those with superscript $1$ at $W$ and time $t$. Each of the following three events has probability at most $\exp(-.005 n^2\log p)$ for all sufficiently large $p$ and then all sufficiently large $n$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Assume that some $A$-slot has moved by at least $\xi/2$ in projective distance. The event is the existence of a pair with $H_{i,0}\ge .80L$ and both $K_{i,0},K_{i,t}\ge .52L$.
\item There is a pair with $D\le\dist(V,W)\le 2D$ and both $H_{i,0},H_{i,t}\ge .80L$.
\item For $t=T$, there is a pair with both $H_{i,0},H_{i,T}\ge .80L$.
\end{enumerate}
The estimates are uniform in the fixed data.
\end{lemma}
\begin{proof}
For the relevant fields use the good self-comparisons and cross-comparisons of Lemma~\ref{cov}. Conditional on their Haar parameters, apply Lemma~\ref{chain} at each of the indicated times and configurations. The total exceptional probability is at most $C e^{-10n^2\log p}$. Outside these exceptions, project each spin to $\calN_\delta$. The resulting tests have thresholds at least $.79L$ for the first field and $.51L$ for the second. The projected distances are at most $3D$ and in case (2) at least $D/2$, since $2\delta<D/2$ for sufficiently large $p$.

Lemma~\ref{geometry} bounds the number of projected pairs by
\begin{equation}\label{entropy}
 (C/\delta)^{n^2}(C/\delta)(CD/\delta)^{n^2}
                           \le \exp(.55 n^2\log p).
\end{equation}
Indeed the leading coefficient in the exponent is $.51+(.51-.48)=.54$. More precisely, the logarithm divided by $n^2\log p$ is at most $.54+.51/n^2+O(1/\log p)$.

For a fixed projected pair we bound the conditional Gaussian probability, without conditioning on the outcome of the chaining test. Two exceedances at level $bL$ with correlation at most $\rho\ge0$ have probability at most $\exp(-2b^2L^2n^2/(1+\rho))$ by the tail of their sum. In (1) the two second scores have correlation at most $2\eta$ by~\eqref{xi} and Lemma~\ref{cov}, even allowing the time rotation. The first score uses independent Gaussian inputs. Thus the probability is at most
\begin{equation*}
 \exp\left[-\left(.79^2+\frac{2\cdot .51^2}{1+2\eta}\right)
                           L^2 n^2\right].
\end{equation*}
The rate in units $n^2\log p$ tends to $.57215$. In (2) the correlation of the first scores is at most $\rho=e^{-pD^2/8}+\eta$ by the lower distance bound. In (3) it is zero by independence of the Gaussian endpoints, conditional on the Haar parameters. The corresponding rates are $.79^2/(1+\rho)$ and $.79^2$, both tending to $.6241$. All three rates exceed $.56$ for sufficiently large $p$. Taking a union bound using~\eqref{entropy} and adding the exceptional probabilities proves the lemma.
\end{proof}

\subsection{Sharing the masks}

\begin{proposition}[Finite chains]\label{pathprop}
For the choices in Section~\ref{sec:words} and sufficiently large fixed even $m$, there are events of probability tending to one on which the following holds. For every finite partition
\begin{equation*}
      0=t_0<t_1<\cdots<t_q=T
\end{equation*}
and every choice of masks $A(t_j),B(t_j)$ and spins $V_i(t_j)$ high for all $i,j$, there exist $i,j$ with $j\ge1$ and
\begin{equation*}
     \dist(V_i(t_{j-1}),V_i(t_j))>D/2 .
\end{equation*}
The masks may change arbitrarily from one partition point to the next.
\end{proposition}
\begin{proof}
We first give the discretizations. With probability tending to one all the Ginibre matrices and their independent copies have $2$-norm at most $2$. Denote this event by $\mathcal E$. On it, for any spin, the change in a score of $b$ rows when time and masks vary is bounded by
\begin{equation}\label{lipmask}
 4\sqrt b\,\left(|\Delta t|+
       \max_{\rm rows}\sum_{\rm occurrences}\|\Delta M\|_2\right).
\end{equation}
Here $M$ runs over mask occurrences in a row, counted with multiplicity. This follows by telescoping and tracial Cauchy--Schwarz, since the rotated coefficient and its derivative have $2$-norm at most $4$. Thus one can choose a fixed mesh $\lambda>0$, with $\lambda<\xi/4$, so rounding each slot and time to within $\lambda$ costs at most $.003L$ per score. When rounding a time we keep the given spin matrix unchanged. This mesh depends only on the parameters preceding $m$. Use ordinary unitary nets from Lemma~\ref{geometry}, a time net including both endpoints (which are kept exact), and a phase net on the circle. In the application with phases use the same bound $.003L$ for rounding both an initial mask and a multiplying phase, by choosing $\lambda$ to allow errors $2\lambda$ per slot. A pair of configurations of all common masks has at most
\begin{equation}\label{mcost}
 (C/\lambda)^{2(h+h')n^2}=\exp(C_* n^2)
\end{equation}
net choices, with $C_*$ independent of $m$. The number of choices per time or phase is independent of $n$.

We exclude three kinds of data on $\mathcal E$. Below, a subset always has $m/2$ indices. All scores in an initial configuration are evaluated at time $0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Displacement of a common mask.} There are two common mask configurations at $0,t$, with some $A$-slot displaced by at least $\xi$ in $\dist$, and a subset with a high spin at each time for each of its indices, the two spins at distance at most $2D$ for each index. Rounding the common masks and time leaves the displacement at least $\xi/2$. For each index we then have the event of Lemma~\ref{pairs}(1).

\item \emph{Exits at separate times.} There are common initial masks and a subset for which each index $i$ has an initial high spin $V_i$ and a high spin $W_i$ at some $t_i$ with $D\le\dist(V_i,W_i)\le 2D$. At $t_i$ allow separate masks $A^i,B^i$ for every index, subject only to every slot of $A^i$ being at projective distance at most $\xi$ from the corresponding slot of $A^0$.

For each index replace $A^i$ by a slotwise phase multiple of $A^0$, using a closest phase in each slot. For the first score the loss is at most $4\sqrt r(p+3)\xi\le .001L$ by~\eqref{lipmask}. Discard the second scores and set any unused $B^i$ to the identity. Round the common initial masks, the individual times and all the individual phases as above. The two first scores still exceed $.80L$ for each index, so Lemma~\ref{pairs}(2) applies. This use of the second score in part (1) allows us to avoid paying for separate nets of full unitary masks at the distinct exit times.

\item \emph{Close endpoints.} There are common configurations at $0,T$ and a subset whose initial and terminal spins are high and at distance at most $2D$ for each index. Round the common masks and apply Lemma~\ref{pairs}(3).
\end{enumerate}

For any fixed choice of the discrete data and subset, the resulting events in Lemma~\ref{pairs} are independent across the indices. All their random parameters are disjoint. We use these unconditional bounds on net events, with $\mathcal E$ needed only for the implications leading to them. A union bound for the three cases intersected with $\mathcal E$ is at most
\begin{equation*}
 3\cdot 2^m(C/\lambda)^{m(h+1)}
 \exp\left(C_*n^2-.005(m/2)n^2\log p\right),
\end{equation*}
where the factor $(C/\lambda)^{h+1}$ per index covers its time and its $h$ phases. None of these choices depends on the length of a partition. Choose $m$ even so that $.005(m/2)\log p>C_*+1$. Intersect $\mathcal E$ with the complement of the union of the forbidden net events. These are measurable events, since the spin constraints for each fixed choice of data are closed on a compact domain. The resulting event has probability tending to one.

Suppose a chain on this event has all its steps at most $D/2$ in every spin. By (3) more than half the spins end at distance greater than $2D$ from their starting points. For each spin that reaches distance at least $D$, record the first index where it does so. Select the earliest $m/2$ such exits, breaking ties arbitrarily. Each of these distances at first exit belongs to $[D,3D/2]$ by the triangle inequality.

At any selected time fewer than $m/2$ spins have exited strictly earlier. All other spins, including every one exiting at this time, are within $3D/2$ of their initial positions. By (1) every $A$-slot at this time is within $\xi$ of its initial value in the projective metric. The selected exits therefore give exactly the data excluded in (2).
\end{proof}

\Needspace{8\baselineskip}
\section{Rotation in the free factor and passage to corners}\label{sec:transfer}

Section~\ref{sec:lower} had to produce matrix witnesses for every prescribed embedding. To exclude a witness in the factor, one well-chosen matrix model suffices. We rotate the parameters in a single ultraproduct and use Proposition~\ref{pathprop} to choose the partition after the proposed witnesses are known.

\begin{proof}[Proof of Proposition~\ref{sep}(2)]
The count in~\eqref{rank} assigns one free generator to each Haar parameter and two to each circular element. Indeed, each first row uses $2(p+1)$ Haar unitaries and each second row uses $2(p+1)+hN$, in addition to one circular element per row. In $M=L(\F_s)$, $s\ge s_0$, use distinct canonical Haar generators for this assignment. For each pair assigned to a circular element, convert the two generators to standard semicirculars $S_1,S_2$ by applying the semicircle quantile function to their normalized angles. These maps are invertible modulo null sets. Take $(S_1+iS_2)/\sqrt2$ as the circular element. Its real and imaginary parts recover both semicirculars, so the parameters and the unused generators generate $M$.

Choose a sequence of matrix sizes tending to infinity and realizations of the model in Section~\ref{sec:paths} satisfying Proposition~\ref{pathprop} at each size, with joint moment convergence for all the inputs, including the independent copies. Use further independent Haar matrices for the remaining generators. Such a sequence exists by Section~\ref{sec:lower} and the probability bound in Proposition~\ref{pathprop}. More explicitly, require the first $j$ joint moments in a countable enumeration to be within $1/j$ of their limits at the $j$th size, and all the Ginibre norms to be at most $10$. Each finite collection of requirements holds with probability tending to one as the size grows.

In the resulting matrix ultraproduct $\mathcal R$, for each $t\in[0,T]$ the rotated inputs and the fixed Haar matrices have the joint law of the chosen generators of $M$ in their circular and Haar coordinates. Indeed, the joint limits of the two Gaussian families are free circular families, and the real orthogonal rotation of each pair preserves this law. Equivalently, expand any rotated moment in powers of $\sin t$ and $\cos t$ and use invariance of the finite-dimensional Gaussian distribution. The joint moment convergence of the unrotated inputs gives the expansion for every $t$ in the same ultraproduct.

We thus have trace-preserving embeddings $\iota_t:M\to\mathcal R$ sending the parameters to these inputs. For every $x\in M$ the map $t\mapsto\iota_t(x)$ is $2$-norm continuous. This holds for polynomials by the rotation formulas, and follows in general by $2$-norm density since all $\iota_t$ are isometries in that norm.

Suppose now that $A,B,V_1,\ldots,V_m$ in $M$ attain the relaxed bounds $.812L,.532L$. Their images under $\iota_t$ attain the same bounds at every $t$. Choose a finite partition so that the ordinary $2$-norm changes of all the spin images are at most $D/4$ between successive points. Lift the images of the unknowns at these points to unitary representatives, using a single copy of each mask at each time. The inequalities~\eqref{high} and the step bounds $D/2$ then hold simultaneously on an ultrafilter-large set of coordinates, by the strict margins and finiteness of the partition. This contradicts the choice of the realizations.
\end{proof}

\subsection{Small ranks}

\begin{proof}[Proof of Theorem~\ref{main}]
In ranks $s\ge s_0$, Proposition~\ref{sep} contradicts existentiality directly. The scores involve finitely many moments, and the unitary witnesses in $\Q$ would yield unitary approximants in $M$ satisfying the relaxed bounds.

For every rank $s$ choose a projection $e\in M$ of trace $1/k$ with $1+k^2\ge s_0$. With normalized corner traces, Dykema's compression formula~\cite[Theorem~2.4]{Dyk} gives
\begin{equation}\label{corner}
       eMe\cong L(\F_{1+k^2(s-1)}),
\end{equation}
where the rank on the right is infinite if $s=\infty$. Also $e\Q e$ is a tracial matrix ultraproduct. Indeed, lift $e$ to projections $e_d$ by spectral cutoff of a self-adjoint lift at $1/2$. The ranks $n'_d$ satisfy $n'_d/n_d\to_\omega 1/k$, so normalization of the corner traces preserves the ideal of $2$-null sequences. One may set $e_d=1$ on any exceptional coordinates with $n'_d=0$.

If $M\subset\Q$ were existential, so would be $eMe\subset e\Q e$. For each moment in the corner replace its variables by $ex_i e$, the unit by $e$, and the trace by $k\tau$. Approximate these finitely many ambient moments with $e$ among the fixed parameters, then compress the approximants. Their norm bounds are preserved. This gives the forbidden high-rank inclusion.
\end{proof}

\Needspace{8\baselineskip}
\section{A single polynomial separating the suprema}\label{sec:single}

The minimum in Section~\ref{sec:words} lies outside the trace. Conjecture~1.2 allows only one trace of a polynomial. We bridge this difference by averaging each constraint over unitary conjugates and subtracting a positive variable. A negative trace survives every such operation. A nonnegative trace can be canceled up to a small $2$-norm error, using a number of conjugates independent of the matrix size.

\begin{lemma}\label{average}
For $T=T^*\in\Q$ and every $b\ge1$ there are unitaries $W_1,\ldots,W_b$ in $\Q$ with
\begin{equation*}
 \left\|\frac1b\sum_{\ell=1}^b W_\ell T W_\ell^*-\tau_\Q(T)1\right\|_2^2
   \le \frac{\|T\|_2^2}{b}.
\end{equation*}
\end{lemma}
\begin{proof}
In a matrix algebra choose independent Haar conjugators. After subtracting the normalized trace, cross terms have mean zero. The expected squared norm is $\|T-\tr_n(T)1\|_2^2/b$, so at least one choice achieves this bound. Apply this argument to self-adjoint representatives and pass to the ultraproduct.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{poly}]
\emph{A uniform system in the ambient factor.} Fix $k,e$ as in~\eqref{corner} and choose the parameters of Proposition~\ref{sep} in $eMe$. Use an ambient unitary tuple $v$, one entry for each unknown, and put $y_a=ev_a e$. Write the scores with corner variables $y$ and with adjoints in place of inverses. For each score form a self-adjoint polynomial expression by taking operator real parts of the row words, retaining the row weights and multiplying by $k$. Subtract $.815L\,1$ for each first score and $.535L\,1$ for each second score. The ambient traces of these expressions are the corner scores minus the specified thresholds. Adjoin the expressions
\begin{equation*}
       -k(e-y_a^*y_a)
\end{equation*}
for every variable. Denote the resulting list by $T_1(v),\ldots,T_J(v)$, with coefficients in $M$.

In every $\Q$ containing $M$, the witnesses in $e\Q e$ from Proposition~\ref{sep}(1) extend by $1-e$ to a tuple $v$ satisfying $\tau_\Q(T_j(v))\ge0$ for every $j$. On the other hand, for some $\gamma>0$,
\begin{equation}\label{system}
        \sup_{v\in\U(M)^{m+h+h'}}\min_j\tau(T_j(v))\le-\gamma .
\end{equation}
Indeed, if all traces were at least $-\delta$, the corner contractions would satisfy $\tau_e(e-y_a^*y_a)\le\delta$ for $\tau_e=k\tau|_{eMe}$. As $0\le e-y_a^*y_a\le e$, their $2$-norm defects in the corner are at most $\sqrt\delta$. By~\eqref{polar} we may replace them by corner unitaries at that cost. Telescoping the finitely many words, with all coefficients fixed and bounded, changes each score by at most $C\sqrt\delta$ for a fixed $C$. Taking $\delta+C\sqrt\delta<.003L$ contradicts Proposition~\ref{sep}(2).

\emph{A negative sum of squares.} Choose $B>0$ bounding all $\|T_j(v)\|$ on unitary tuples in any extension, for instance by the triangle inequality. Take fresh unitary variables $w_j,W_{j\ell}$ and set
\begin{equation}\label{squares}
  A_j=\frac1b\sum_{\ell=1}^b W_{j\ell}T_j(v)W_{j\ell}^*
             -\frac B2(1+\re w_j),\qquad
  P_0=-\sum_{j=1}^J A_j^2 .
\end{equation}
Here $\re w=(w+w^*)/2$. In $M$, at least one $A_j$ has trace at most $-\gamma$ by~\eqref{system} and positivity of the subtracted term. Hence $\tau(P_0)\le-\gamma^2$ by Cauchy--Schwarz. In $\Q$, take the simultaneous witnesses and scalar phases $w_j$ for which the subtracted term equals $\tau_\Q(T_j(v))1$. Lemma~\ref{average} allows choices of the conjugators with $\tau_\Q(P_0)\ge-JB^2/b$. Fix $b$ so large that $JB^2/b\le\gamma^2/4$.

\emph{Removing the coefficients.} Approximate the finitely many coefficients from $M$ by uniformly bounded $*$-polynomials in the canonical generators $u$ in $2$-norm, using Kaplansky density followed by norm approximation. Take self-adjoint parts in the expressions for $A_j$ to preserve their symmetry formally. The error in the trace of~\eqref{squares} tends to zero uniformly over all auxiliary unitaries in $M$ and in every $\Q$ containing $M$. Indeed, telescope each monomial, estimating the changed coefficient in $2$-norm and the remaining factors in operator norm. Both coefficient bounds are preserved by the embedding. Choose the error smaller than $\gamma^2/8$. The resulting scalar polynomial $P$, still a negative sum of squares, satisfies
\begin{equation}\label{ultragap}
      \Lambda_\Q(P,u)\ge\Lambda_M(P,u)+\gamma^2/2
\end{equation}
for every embedding.

\emph{A moment neighborhood.} If~\eqref{uniform} failed for $\varepsilon=\gamma^2/4$, choose sizes $n_d\ge d$ and violating tuples whose first $d$ word traces in an enumeration differ from those of $u$ by less than $1/d$. Their ultraproduct defines an embedding of $M$ by moment convergence. The supremum in that ultraproduct is the ultralimit of the matrix maxima, by unitary lifting in one direction and taking coordinatewise maximizers in the other. This contradicts~\eqref{ultragap}.
\end{proof}

\Needspace{8\baselineskip}
\section{A uniform norm gap for a centered unitary}\label{sec:norm}

For a tracial inclusion $M\subset\Q$ and $C\ge1$, define $R_C$ as follows. For every $\ell\ge1$ write $N=M_\ell(M)$ and $P=M_\ell(\Q)$. For every unitary $Y\in P$ with $E_N(Y)=0$, require that
\begin{equation}\label{coeff}
    \tau_P(Y^*aYb),\qquad a,b\in N,
\end{equation}
be approximable on every finite set to arbitrary accuracy by $\tau_N(Z^*aZb)$ with $Z\in N$, $\|Z\|\le C$. Here $E_N$ is the trace-preserving conditional expectation. The distinction between norm one and a larger norm is significant. For free group factors of finite rank at least two the criterion at norm one characterizes existentiality, whereas weak coarseness gives a bound of two even with additional linear tests~\cite[Theorem~5.2]{Sun}. We give a finite quantitative obstruction near one. The block construction is included in full.

\subsection{Encoding products with an error bound}

\begin{lemma}\label{encode}
Let $M$ be a separable $\mathrm{II}_1$ factor in $\Q$. Fix a formal list of words of lengths at most $d_0\ge1$ in finitely many unitary unknowns, unitary parameters and their adjoints. There is an integer $\ell_0$ depending only on the list with the following property. For $\ell\ge \ell_0$ and fixed parameter values in $M$, there is a finite set of pairs of contractions in $M_\ell(M)$ such that every choice of unknowns in $\Q$ determines a centered unitary $Y\in M_\ell(\Q)$ with the following implication.

Let $0<\beta\le1$ and $\rho=\beta/100$. If $Z\in M_\ell(M)$ has norm at most $\sqrt{1+\beta^2}$ and matches the coefficients~\eqref{coeff} on these pairs within $\rho^2/\ell$, then some unitary replacements for the unknowns in $M$ match the traces of all listed words within $14d_0\beta$, with parameters fixed.
\end{lemma}
\begin{proof}
Use separate labels for $y_0=1$, the positive letters and all nonempty prefixes, even when their values coincide. For each extension of a prefix $y_i$ by a positive letter $y_j$ to $y_k$ designate the relation $y_i y_j=y_k$. For extension by $y_j^*$ designate $y_k y_j=y_i$. Write $y_0,\ldots,y_f$ for all the labels.

Choose $u\in\U(\Q)$ with $E_M(uy_i)=0$ for all $i$. To see this, take a countable $2$-dense subset of the unit ball of $M$ with contractive lifts. At matrix size $n_d$, test the first $n_d$ elements against all the lifted $uy_i$, using unitary lifts for $y_i$. For Haar $U$, $\E|\tr_n(UT)|^2=\|T\|_2^2/n^2$. Thus the expected sum of all squared errors is at most $(f+1)/n_d$. A deterministic choice and passage to the ultraproduct give the assertion.

Set $w_i=uy_i$. Form a block diagonal unitary $Y$ with singleton blocks $w_i$ and, for each designated relation, a block
\begin{equation*}
       \frac1{\sqrt2}\begin{pmatrix}w_i&w_k\\w_0&-w_j\end{pmatrix}.
\end{equation*}
Indeed, $w_i^*w_k=w_0^*w_j$, so the columns are orthonormal. All entries are centered over $M$. The total size $\ell_0$ depends only on the list, using separate labels even for coincident values. For any $\ell\ge \ell_0$ fill the remaining diagonal positions with $w_0$.

\emph{The tests.} Write $E_{ab}(c)$ for the matrix with $c$ in entry $(a,b)$ and zeros elsewhere, and $E_{ab}=E_{ab}(1)$. Take the pairs
\begin{equation*}
     (E_{ag},E_{db}(c)),\qquad 1\le a,b,g,d\le \ell ,
\end{equation*}
where $c$ runs through $1$ and the parameter unitaries. They depend only on the block size and the fixed parameters. The corresponding test on $Z$ is
\begin{equation*}
  \tau_N(Z^*E_{ag}ZE_{db}(c))=\ell^{-1}\tau_M(Z_{ab}^*Z_{gd}c).
\end{equation*}
Consequently all the indicated entry inner products agree with those for $Y$ up to $\rho^2$.

Write $z_i$ for the entries in the singleton positions of $Z$, and $C=\sqrt{1+\beta^2}$. We have
\begin{align*}
   \big|\|z_i\|_2^2-1\big|&\le\rho^2,&
   |\tau_M(z_0^*z_i)-\tau_\Q(y_i)|&\le\rho^2.
\end{align*}
For parameter labels $\|z_i-z_0 y_i\|_2\le2\rho$. In each double block, an entry of $Z$ corresponding to $\pm w_i/\sqrt2$ lies within $2\rho$ of $\pm z_i/\sqrt2$ in $2$-norm. Both assertions follow by expanding the squared distance. In the first, the mixed term uses $c=y_i$ and the diagonal terms use $c=1$. In the second, all tests use $c=1$ and the sum of absolute coefficients in the expansion is $(1+1/\sqrt2)^2<4$.

\emph{Recovering unitaries and products.} Let $D_1$ be a principal block of $Z$ in a singleton or double position. With the normalized trace of that block, $|\|D_1\|_2^2-1|\le2\rho^2$ and $\|D_1\|\le C$. Thus
\begin{equation*}
 \|D_1^*D_1-1\|_2^2
   \le 1+(C^2-2)\|D_1\|_2^2\le\beta^2+2\rho^2 .
\end{equation*}
Use~\eqref{polar} on the singleton entries to obtain unitaries $v_i$ within $\beta+2\rho$ of $z_i$. For parameter labels set $v_i=v_0 y_i$ instead. Then $\|z_i-v_i\|_2\le\beta+4\rho$ for every $i$.

For a relation $y_i y_j=y_k$, let $D_1$ be its actual double block and $D_2$ the displayed double block with $w$ replaced by $v$. The normalized $2$-norm of their difference is at most
\begin{equation*}
    \sqrt2\big(2\rho+(\beta+4\rho)/\sqrt2\big)
            \le\beta+7\rho .
\end{equation*}
Since $\|D_1\|\le\sqrt2$ and $\|D_2\|\le2$ by the entry bounds, we obtain
\begin{equation*}
 \|D_2^*D_2-1\|_2
    \le\beta+2\rho+(\sqrt2+2)(\beta+7\rho)<5\beta .
\end{equation*}
This last norm equals $\|v_i^*v_k-v_0^*v_j\|_2/2$, since the diagonal entries of the defect vanish. Put $x_i=v_0^*v_i$. Then $x_0=1$, the parameter letters are fixed, and
\begin{equation*}
    \|x_i x_j-x_k\|_2\le10\beta,\qquad
    |\tau_M(x_i)-\tau_\Q(y_i)|\le4\beta .
\end{equation*}
The trace estimate uses $\rho^2+(1+C)(\beta+4\rho)\le4\beta$. For a negative extension the reversed relation gives $\|x_i x_j^*-x_k\|_2\le10\beta$. Telescoping along the prefixes and adding the final trace error gives the bound $14d_0\beta$.
\end{proof}

\subsection{The obstruction at level one}

\begin{corollary}\label{gap}
There exist $\eps_*,\zeta>0$ such that for every $M=L(\F_s)$, $2\le s\le\infty$, there is a finite set $\mathcal T$ of pairs of contractions in $M$ with the following property. For every embedding $M\subset\Q$ some unitary $Y\in\Q$ satisfies $E_M(Y)=0$ and
\begin{equation}\label{gaptest}
 \inf_{\substack{Z\in M\\\|Z\|\le1+\eps_*}}
 \max_{(a,b)\in\mathcal T}
 \left|\tau_\Q(Y^*aYb)-\tau_M(Z^*aZb)\right|\ \ge\ \zeta .
\end{equation}
In particular $R_{1+\eps_*}$ fails already at level one.
\end{corollary}
\begin{proof}
Each circular coefficient in~\eqref{h}--\eqref{k} is a linear combination of four unitaries with sum of absolute coefficients at most $4$. Indeed its real and imaginary parts have norm at most $2$, and a self-adjoint contraction $a$ is the real part of $a+i(1-a^2)^{1/2}$. After expansion all words have length at most
\begin{equation*}
       d_0=4p+6+2hN .
\end{equation*}
A first row has three initial letters, $3(p+1)$ letters in the lists $C_{ij}$ and $p$ spin letters. A second row adds $2hN$ letters. Put
\begin{equation*}
 \beta_*=\min\left\{1,\frac{.001L}{56d_0\sqrt{\max(r,r')}}\right\},
 \qquad \eps_*=\sqrt{1+\beta_*^2}-1 .
\end{equation*}
Choose $k\ge \ell_0$ for this formal list so large that $1+k^2\ge s_0$, and take $\zeta=(\beta_*/100)^2/k$. These choices are independent of $s$ and the embedding.

Fix matrix units of size $k$ in $M$, with $e=e_{11}$. They identify the original inclusion with $M_k(eMe)\subset M_k(e\Q e)$, with normalized traces and entrywise corner expectation. By~\eqref{corner} we can fix the parameters in $eMe$ before choosing an embedding. Take $\mathcal T$ to be the tests of Lemma~\ref{encode} for these corner parameters with $\ell=k$, transported back to $M$.

Given the embedding, apply Proposition~\ref{sep}(1) in $e\Q e$ and form the centered unitary of Lemma~\ref{encode} from its witnesses. It is a single centered unitary $Y$ in $\Q$. If $Z$ as in~\eqref{gaptest} matched the tests within $\zeta$, the lemma would give unitaries in $eMe$ with error in every score at most
\begin{equation*}
        56d_0\sqrt{\max(r,r')}\,\beta_*\le .001L .
\end{equation*}
They would attain $.814L,.534L$, contrary to Proposition~\ref{sep}(2).
\end{proof}

The constants in~\eqref{gaptest} give a strict lower bound, with no claim of optimality. The use of a corner serves two purposes. It supplies the many independent parameters needed for the scores and it puts the entire matrix of product relations inside the original inclusion.

\end{document}